\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.20in,headheight=14pt]{geometry}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={The sharp real Grothendieck inequality for five columns}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{D}

\newcommand{\B}{\mathcal B}

\newcommand{\Z}{\mathcal Z}

\title[The sharp Grothendieck inequality for five columns]{The sharp real Grothendieck inequality for five columns}
\author{Nazeeh Abdul-Hadi\\ Independent Researcher, Blacksburg, VA, USA\\ \texttt{nazeeh.hadiabdul@gmail.com}\quad ORCID: 0009-0002-8713-2577}
\date{December 2026}
\begin{document}
\begin{abstract}
For every real matrix with five columns and any finite number of
rows, the vector score in a real Hilbert space is at most $\sqrt2$
times the sign score. This constant is sharp. For prescribed unit
column vectors and at least two rows the value is attained exactly when two
of them are orthogonal. We also characterize the matrices attaining
equality by grouping the rows of weighted CHSH matrices.
The construction specifies the pair moments of a sign law by
$x/2+x|x|/8$ at a column inner product $x$. The five remaining
moments are free. We eliminate them by the positive dependences on
$26$ normals. Two cases follow from the triangle inequality.
For the others a certificate of rational quadratic inequalities
covers the full set of Gram matrices. Two exact verifiers accompany
the proof.
\end{abstract}
\maketitle

\section{The five-column problem}
For a real $m$-by-$5$ matrix $M$ write
\[
 C(M)=\max_{b\in\{\pm1\}^5}\sum_{i=1}^m |M_i b|,
 \qquad Q_y(M)=\sum_{i=1}^m\left\|\sum_{j=1}^5 M_{ij}y_j\right\|,
\]
where $M_i$ denotes row $i$ and $y_1,\ldots,y_5$ are unit vectors
in a real Hilbert space. The first expression is the largest
absolute score with signs on both sides. The second is the largest
absolute score with unit row vectors and the given column vectors.
Indeed one may choose each row vector separately in the direction
of the corresponding sum, arbitrarily if the sum vanishes. Denote
the maximum of $Q_y$ in dimension $d$ by $Q_d$ and the supremum
of $Q_d(M)/C(M)$ over nonzero matrices of this width and all
$m$ by $K_{d,5}$.

\begin{theorem}\label{main}
For every such matrix and every choice of unit column vectors,
\[
 Q_y(M)\le\sqrt2\,C(M).
\]
For fixed $y$ and $m\ge2$, the maximum ratio is $\sqrt2$ if and
only if some pair of columns is orthogonal. In particular,
$K_{d,5}=\sqrt2$ for $d\ge2$.
\end{theorem}

For the lower bound use two rows $e_i+e_j$ and $e_i-e_j$ in
the standard basis of $\R^5$, the CHSH example \cite{CHSH}.
The sign value is $2$ and an orthogonal pair gives $2\sqrt2$.
Zero rows or columns can be added freely. In dimension one or
with only one row the optimal ratio is one.

Li \cite{Li} determined the maximum for two to four settings on
both sides. Marseille Team Maths \cite[Sec.~13]{MTM} proved the
sharp four-column bound with arbitrary row count, including the
orthogonal-pair criterion. For five columns they gave the upper
bound $1.43933537526$ and reported numerical evidence for the
value $\sqrt2$. We use their reduction to finitely many tests.
Our proof allows the number of rows and the real vector dimension
to vary independently. The dimension of the ambient space may
always be reduced to the span of the five columns. The constant
with vector dimension five and unrestricted matrix size is a
different problem.

Theorem~\ref{main} has a direct physical consequence. For a
two-qubit Werner state of visibility $v$ the binary spin
correlation is $-v\,x_i\cdot y_j$. On finite menus the convex
hull of sign products has support function $C$. Thus for
$v\le1/\sqrt2$ every menu with at most five measurement lines on
one side admits a local model, by separation and transposition
\cite{AGT}. A line also covers its negative by reversing the
output. A common independent fair sign applied to both lists
sets both means to zero and preserves the correlations, hence
gives the joint probabilities $(1-ab\,v\,x_i\cdot y_j)/4$.
The result is sharp for this class of menus. It leaves open the
case $v=173/250$ with unrestricted menu sizes.

\section{A sign law with five free moments}
Write $Y a=\sum_{j=1}^5 a_jy_j$,
$G=(\ip{y_i}{y_j})$ and $x_{ij}=G_{ij}$ for $i<j$.
We seek a distribution on signs $b$ such that
\begin{equation}\label{test}
 \E|a\cdot b|\ge N_a,\qquad N_a=\|Ya\|/\sqrt2,\qquad a\in\R^5.
\end{equation}
Given this law, apply \eqref{test} to all rows and sum. The
expected sign value is bounded by $C(M)$.

\begin{lemma}[{\cite[Sec.~13]{MTM}}]\label{rays}
It suffices to test all coordinate permutations and sign changes
of
\[
 (1,1,0,0,0),\quad (1,1,1,1,0),\quad (2,1,1,1,1).
\]
There are $20$, $40$ and $80$ such rays up to overall sign.
\end{lemma}

\begin{proof}
The hyperplanes $a\cdot b=0$ partition the row space into
polyhedral cones. The left side of~\eqref{test} is linear on
each closed cone, while the right side is subadditive and
positively homogeneous. Each cone is pointed because the signs
span $\R^5$. Every extreme ray is perpendicular to four
independent signs. Take the $16$ signs up to overall reversal.
For each of their $\binom{16}{4}$ subsets take the five signed
maximal minors. Discard the zero vector, divide by the greatest
common divisor, and make the first nonzero entry positive.
Removing duplicates gives the three lists above. The calculation
is included in \texttt{polar.py}. As a check, the absolute
entries of a primitive ray are at most two, since each minor has
absolute value at most $16$ by Hadamard's inequality and is divisible
by $8$ by subtraction of the first row from the other three.
\end{proof}

\subsection{The pair constraints}
Let $\B=\{c\in\{\pm1\}^5:\prod_i c_i=1\}$. Each sign pair
$\{b,-b\}$ has exactly one member in $\B$. We assign total mass
$p_c$ to this pair, split equally. Write
\begin{equation}\label{law}
 P_c=16p_c=1+\sum_{i<j} c_i c_j d_{ij}+\sum_i c_i r_i .
\end{equation}
The characters $1,c_i c_j,c_i$ are distinct on $\B$ and form
an orthogonal basis. Consequently the masses sum to one and
the pair and complementary four-point moments are $d_{ij}$ and
$r_i$ respectively, provided $P_c\ge0$. The same formula
defines a signed functional for arbitrary real $d_{ij},r_i$.

Set
\begin{equation}\label{pair}
 \dd(t)=\frac{t}{2}+\frac{t|t|}{8},\qquad
 d_{ij}=\dd(x_{ij}).
\end{equation}
For $-1\le t\le1$,
\[
 (1+\dd(t))^2-(1+t)
 =\frac{t^2+t|t|}{4}+\frac{|t|^3}{8}+\frac{t^4}{64}.
\]
Since $1+\dd(t)>0$ and $1+\dd(t)+\sqrt{1+t}<4$, it follows that
\begin{equation}\label{gap}
 1+\dd(t)-\sqrt{1+t}\ge |t|^3/32.
\end{equation}
The expected absolute value on $e_i+s e_j$ is $1+s d_{ij}$
for $s=\pm1$. Thus all pair tests hold, with equality only
for $x_{ij}=0$.

\subsection{The remaining linear constraints}
Write $e=(j,k)$ for an edge with $j<k$, and $a_e=a_j a_k$
when $a$ has five coordinates. In particular
\[
 N_a=\sqrt{\tfrac12\sum_i a_i^2+\sum_e a_e x_e}.
\]
To avoid ambiguity, for an array indexed by edges, $d_e$ or
$x_e$ denotes its entry at $e$. Every remaining constraint is
of the form $z\cdot r\ge H$, with
\[
 z\in\Z=\B\cup\{\pm e_i:1\le i\le5\}.
\]
The slack means $z\cdot r-H$. Here is the complete list.
\begin{enumerate}
\item For $z=c\in\B$, the nonnegativity constraint has slack
$P_c$ and right side
\[
 H=-1-\sum_e c_e d_e.
\]
\item For the same $z$ and any $i$ let $a=c-3c_i e_i$.
Use slack $4(\E|a\cdot b|-N_a)$. The right side is
\[
 H=-9+\sum_e (4\,\mathbf{1}_{\{i\in e\}}-1)c_e d_e+4N_a.
\]
In fact $|a\cdot b|=2-\sum_{j\ne i} c_i c_j b_i b_j
+4\,\mathbf{1}_{\{b=\pm c\}}$. This follows by counting the
agreements relative to $c_i b_i$.
\item For $z=\pm e_i$ choose $c\in\B$ with $c_i=-z_i$.
Let $a=c-c_i e_i$, taking only the choices whose first
nonzero coordinate is positive. The slack is
$2(\E|a\cdot b|-N_a)$ with right side
\[
 H=-3-\sum_e a_e d_e+2N_a .
\]
Indeed $2|a\cdot b|=3+\sum_e a_e b_e-
\prod_{j\ne i}c_j b_j$ by the three possible absolute values
of a sum of four signs.
\end{enumerate}
There are six choices for each sign normal and four for each
coordinate normal. Each test in the last two classes of
Lemma~\ref{rays} occurs once up to overall sign.
\section{Eliminating the four-point moments}
By Farkas' lemma for linear inequalities, the vector $r$ exists
if and only if every nonnegative linear combination cancelling
the normals has nonpositive combined right side. One can first
keep the largest $H$ at each normal. Thus it suffices to take
all choices of one right side per used normal in each minimal
positive dependence.

Here and below a minimal positive dependence is a relation
$\sum_z \lambda_z z=0$ with positive coefficients on its
support, minimal under inclusion of supports. Such a relation
has a one-dimensional nullspace on that support. Otherwise one
could vary the coefficients in another null direction until one
of them vanishes. In particular it has at most six terms. We
normalize it to relatively prime integers. Every nonnegative
dependence is a sum of nonnegative multiples of these. Subtract
the largest possible multiple of a minimal one on the support
and continue. For repeated normals the same decomposition may
retain the labels of the constraints. A minimal dependence
cannot contain two copies of the same normal.

\subsection{Enumeration}
Permute the five coordinates and change the signs of an even
number of them. This gives $1920$ symmetries. For a sign change
$s$ the pair $x_{ij},d_{ij}$ is multiplied by $s_i s_j$ and
the four-point coordinate $r_i$ by $s_i$. The signed permutation
therefore preserves the system, with the same permutation and
sign changes applied to the columns.

Order $\B$ lexicographically with $+1$ preceding $-1$. Label
its members $0,\ldots,15$, followed by the positive coordinate
normals $16,\ldots,20$ and the negative ones $21,\ldots,25$.
The table gives representatives. An exponent on a label denotes
its coefficient, with coefficient one understood. The last
column counts the choices of right sides after quotienting by
the symmetries that preserve that weighted relation.
\begin{equation}\label{reps}
\begin{array}{ccl r}
 & & \text{normal labels with multiplicities}&\text{choices}\\ \hline
 0&&16,\ 21&1\\
 1&&0,\ 21,\ 22,\ 23,\ 24,\ 25&85\\
 2&&0,\ 12,\ 23^2,\ 24^2,\ 25^2&137\\
 3&&0,\ 15,\ 25^2&15\\
 4&&0,\ 6,\ 10,\ 12,\ 24^4,\ 25^4&526\\
 5&&0,\ 6,\ 10,\ 13,\ 24^2,\ 25^2&1937\\
 6&&0,\ 1,\ 14,\ 15&65\\
 7&&0,\ 3,\ 5,\ 9,\ 14^2,\ 25^2&1506\\
 8&&0,\ 1,\ 2,\ 4,\ 8,\ 15^3&571
\end{array}
\end{equation}

Here is a short procedure to verify completeness. A dependence
on coordinate normals alone is an opposite pair. If there are
$k\ge1$ sign normals, a minimal relation uses at most one
coordinate normal at any given coordinate. Project the sign
normals onto the coordinates without such a normal. Their
matrix has rank $k-1$, since the coefficients of the coordinate
normals are uniquely determined by those of the signs. Choose
$k-1$ independent coordinates and permute them to the front.
By an even sign change we can make one sign normal all positive.

For $k=1,\ldots,6$, choose $k-1$ of the other $15$ signs.
Compute signed maximal minors on the first $k-1$ coordinates,
including the empty determinant one for $k=1$.
Keep the lists that are strictly of one sign and take absolute
values divided by their common divisor. Cancel each remaining
nonzero coordinate of the weighted sum with the corresponding
opposite unit normal. Every result occurs among the images of
\eqref{reps}. The union has $477$ elements.

\subsection{A uniform scalar comparison}
For a representative and a choice of right sides write the
sum with the indicated positive weights as
\begin{equation}\label{combined}
 L(x,d)=-b+\sum_e v_e d_e+
 \sum_{j=1}^m w_j\sqrt{c_j+\sum_e A_{je}x_e}.
\end{equation}
Here $m$ counts radical terms within this expression,
$c_j$ is the half sum of squares of the corresponding row
and $A_{je}$ is the product of its entries on edge $e$.
The integer $w_j$ includes both the test multiplier and the
coefficient in the dependence. All constants in \eqref{combined}
are determined by the three formulas in Section~2.

\begin{lemma}\label{comparison}
For $x$ from any correlation matrix $G$, set $d_e=\dd(x_e)$.
In $4841$ of the $4843$ choices in~\eqref{reps} one has
$L(x,d)<-1/12000$. Each other case has the form
below with $w=4$ and signs $s=\pm1$, for arbitrary $d$.
\begin{equation}\label{exception}
 L(x,d)=w\left(N_a-\sum_{(i,k,s)}(1+s d_{ik})\right).
\end{equation}
Here $a$ is a sum of the corresponding vectors
$\pm(e_i+s e_k)$. In particular these cases also have
$L(x,\dd(x))\le0$.
\end{lemma}

\begin{proof}
First consider the two exceptional choices. In row 3 of
\eqref{reps} the absolute value test uses
$a=(1,1,-1,-1,0)$. Split it as
\[
 (e_1+e_2)-(e_3+e_4).
\]
In row 6 the test uses $a=(2,-1,-1,-1,1)$ up to overall sign,
and the split is
\[
 (e_1-e_4)+(e_1+e_5)-(e_2+e_3).
\]
All other terms of the respective dependences are positivity
constraints. Direct addition gives~\eqref{exception}. Apply the
triangle inequality and~\eqref{gap}. Equality requires the two
columns in each pair to be orthogonal and the images of the signed
summands under $Y$ to lie on a common positive ray.

For completeness we specify the integer calculation for all
other choices. The numerical certificate is \texttt{pentagon.json}.
It consists of one tree for each choice in~\eqref{reps}.
Start with the ten intervals $[-1,1]$, ordered lexicographically
by edge. An internal node bisects one interval into its two
closed halves. Thus every correlation matrix is covered,
including singular matrices and points on subdivision boundaries.
No feasibility test is needed on individual boxes.

At a leaf the integers give positive $p_j$ and a symmetric
positive definite integer matrix $R$ of order five. Write
$S=2^{31}$. Use the tangent inequality
\[
 S w_j\sqrt{u}\ \le\ p_j u+\frac{S^2 w_j^2}{4p_j}
 \qquad(u\ge0).
\]
Each radicand is nonnegative on the correlation matrices.
Add $\tr(RG)\ge0$, using the positive semidefiniteness of $G$.
On an edge let
\[
 B_e=2R_{ik}+\sum_j p_j A_{je}\quad(e=(i,k)),\qquad
 q_e(t)=\left(\frac{S v_e}{2}+B_e\right)t+
                \frac{S v_e}{8}t|t|.
\]
For the current interval $I_e$, $S L(x,\dd(x))$ is at most
\begin{equation}\label{bound}
 -Sb+\tr R+\sum_j\left(p_j c_j+
  \left\lceil\frac{S^2 w_j^2}{4p_j}\right\rceil\right)
 +\sum_e\left\lceil\max_{t\in I_e}q_e(t)\right\rceil .
\end{equation}
The last maximum needs only the endpoints, zero if present,
and the vertex of a concave quadratic when it lies on the
corresponding half-interval. All these tests are rational.

The primary calculation verifies the following counts and
upper bound. The second evaluates the same expression without
the individual ceilings, taking one ceiling at the end.
\[
\begin{array}{lr}
 \text{Nonempty trees}&4841\\
 \text{Interval bisections}&203\\
 \text{Leaves}&5044\\
 \text{Maximum depth}&10\\
 \text{Largest integer in \eqref{bound}}&-184286\\
 \text{Largest upper bound with one ceiling}&-184288
\end{array}
\]
Since $184286\cdot12000>2^{31}$ this proves the strict
comparison. Section~\ref{implementation} describes the encoding
and the two enumerations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{comparison} and the alternative for linear
inequalities give $r$ satisfying the whole system. Thus
\eqref{law} gives a probability law. By the pair comparison and
Lemma~\ref{rays}, it satisfies~\eqref{test} for all rows.

To see the strict assertion quantitatively, put
\[
 \delta=\min_{i<j}|x_{ij}|,\qquad
 \eta=\min\{1/144000,\delta^3/48\}.
\]
The two exceptional expressions are at most $-\delta^3/4$ by
\eqref{gap} and \eqref{exception}. The sum of the coefficients of
a primitive dependence is at most $12$ by the table. One may
therefore increase every right side by $\eta$ and still satisfy
every test for feasibility. For the resulting law the slack in
\eqref{test} is at least $\eta/4$ on the primitive rays, including
the pair rays by \eqref{gap}. Their images under $Y$ have norm at
most six. Extending over each cone as before gives
\[
 C(M)\ \ge\ \left(1/\sqrt2+\eta/24\right)Q_y(M).
\]
This is strict relative to $1/\sqrt2$ when $\delta>0$ and
$Q_y(M)>0$. Every nonzero matrix has $C(M)>0$. The CHSH example
proves the other direction.
\end{proof}
\section{All equality cases}
The strictness in Lemma~\ref{comparison} gives more than the
value of the constant. It determines how the rows of an
extremizer can use orthogonal pairs.

\begin{theorem}\label{equal}
Let $M\ne0$ and fix the unit vectors $y_j$.
Then $Q_y(M)=\sqrt2\,C(M)$ if and only if $M$ can be obtained
as follows.
\begin{enumerate}
\item Use a finite list of rows $t(e_i+s e_k)$, each with an
optional overall minus sign, where $i<k$, $y_i\perp y_k$,
$s=\pm1$ and $t>0$. For each pair $(i,k)$ the sums of $t$ at
the two signs $s$ must be equal.
\item Partition the list into groups and add the rows in each
group. Within a group their images under $Y$, including the
overall signs, must be positive multiples of a common vector.
Zero rows can be added and the rows may be reordered.
\end{enumerate}
\end{theorem}

By dividing weights as needed, the initial list consists of
weighted CHSH blocks up to signs of individual rows.

\begin{proof}
For an initial row the absolute sign score is
$t(1+s b_i b_k)$ and the vector norm is $\sqrt2\,t$.
Balance makes the total sign score constant. Adding rows within
a group preserves the vector score and cannot increase the sign
score. Theorem~\ref{main} now gives equality.

Conversely, write each row as a positive combination of primitive
rays of a common closed cone for that row, omitting zero rows.
This refinement leaves every absolute sign sum unchanged.
It cannot decrease the vector score and hence preserves it by
Theorem~\ref{main}. In particular equality holds in the triangle
inequality in every row. Let $w_a\ge0$ collect the weights on
each primitive ray up to overall sign, and let
$F_a=\E|a\cdot b|$ under the signed masses~\eqref{law}.
Use arbitrary real $d,r$ for the moment. With $C=C(M)$ we have
the identity
\begin{equation}\label{dual}
 C-\sum_a w_a N_a
 =\sum_{c\in\B}\frac{C-\sum_a w_a |a\cdot c|}{16}\,P_c
   +\sum_a w_a(F_a-N_a).
\end{equation}
This follows by expansion and normalization of the masses.
The coefficients of the slacks on the right are nonnegative,
using the factors two and four in Section~2 to express the
nonpair terms in our normalization.

The left side vanishes. The pair slacks do not depend on $r$.
Since \eqref{dual} holds for all $r$, the other terms form a
nonnegative dependence on the normals. Decompose it into minimal
ones, retaining the labels of the terms. Each such contribution
is a positive multiple of $-L(x,d)$, since the coefficient of
$r$ cancels. At $d=\dd(x)$ every contribution, including each
pair slack with positive weight, must vanish separately.

Thus every contributing dependence is of the form
\eqref{exception} up to symmetry. Each contains only one
nonpair test. Replace its row by the indicated signed pairs.
More explicitly, for a multiple $\gamma$ of that dependence,
the weight being replaced is $\gamma w$ on the test row,
because $w$ includes its slack multiplier. Give each pair this
same weight. Such replacements exhaust the original nonpair
weights, allowing weights to be split. By the equality condition
in~\eqref{exception}, the new pairs are orthogonal in column
space and their signed images align with the image of the
replaced row. The original pair tests with positive weights
also use orthogonal columns by~\eqref{gap}.

Finally return to arbitrary $d$. For each of these replacements,
the equality $N_a=\sum N_{\rm pair}$ at our fixed $y$ shows
that $-L(x,d)$ is the weighted sum of the corresponding pair
slacks $1+s d_{ik}-N_{\rm pair}$. Hence the right side
of~\eqref{dual} is now a sum of pair slacks vanishing identically
in the independent variables $d_{ik}$. Each linear coefficient
is zero, exactly the required balance condition. Restore the
overall signs and split the weights among the original rows.
The two stages of triangle equality ensure alignment in each
group. The pair images have norm $\sqrt2$ before weighting, so
no nonempty group used in this argument has zero image.
\end{proof}

For example, in $\R^3$ choose orthonormal $u,v,w$ and let
\[
 y_1=u,\quad y_2=v,\quad
 y_3=(u+v)/2+w/\sqrt2,\quad
 y_4=(u+v)/2-w/\sqrt2,\quad y_5=w.
\]
Then $y_1+y_2=y_3+y_4$. The matrix with rows
\[
 e_1+e_2+e_3+e_4,\quad e_1-e_2,\quad e_3-e_4,\quad
 e_1+e_5,\quad e_1-e_5
\]
has $C=6$ and $Q_y=6\sqrt2$. It uses all five lines and
illustrates why the grouping in Theorem~\ref{equal} is useful.
\section{A consequence for sparse matrices}\label{sparse}
The choice of pair moments in \eqref{pair} is independent of the
other three columns. This permits a limited extension to arbitrarily
many columns.

\begin{corollary}\label{glue}
Let $M$ be a real finite matrix of any width. Suppose the vertices
of a finite tree carry sets of column indices $B_t$ with the
following properties.
\begin{enumerate}
\item Each $B_t$ has at most five elements, and adjacent sets
intersect in at most three elements.
\item For each column the vertices whose sets contain that column
form a nonempty connected subtree.
\item The support of every row is contained in some $B_t$.
\end{enumerate}
Then $Q_y(M)\le\sqrt2\,C(M)$ for every choice of unit column vectors.
\end{corollary}

\begin{proof}
Use the sign law of Section~2 in each set, padding sets of size
less than five with arbitrary columns and then taking marginals.
On a set of at most three signs every odd moment is zero by
simultaneous negation. All remaining moments are the constant and
the pair moments \eqref{pair}. They determine the distribution
by the character expansion on the sign cube. Thus neighboring
laws agree on their intersection.

Root the tree and sample the sets in parent-before-child order.
When a new set is added, its intersection with previously sampled
indices equals its intersection with its parent by connectedness.
Sample the new signs by the conditional law in this set, choosing
arbitrarily on conditioning events of probability zero.
Induction preserves each prescribed marginal. Every row therefore
satisfies~\eqref{test} under one common sign law. Sum over rows.
\end{proof}

For example every row may use three fixed columns and up to two
columns private to its group. This conclusion bounds the indicated
Bell functionals. An arbitrary functional on the same measurement
menus need not have these supports.
\subsection{A different condition on individual rows}
For any row $a$, let $a^*_j$ be its absolute entries in decreasing
order and set
\[
 L(a)=\min\left\{\sum_{j>3}a^*_j,\
                  \big(\|a\|_1-2\|a\|_\infty\big)_+\right\}.
\]
The second term vanishes if a largest entry in magnitude
dominates the sum of the remaining magnitudes.

\begin{proposition}\label{short}
For any real matrix, without a restriction on the support graph,
\[
 C(M)\ \ge\ \frac{Q_y(M)}{\sqrt2}
       -\left(1+\frac1{\sqrt2}\right)\sum_i L(M_i).
\]
In particular, the sharp factor $\sqrt2$ suffices whenever each
row has at most three nonzero entries or has a dominant entry.
\end{proposition}

\begin{proof}
This assertion uses a common random hyperplane \cite{GW}.
Attach to each column a separate unit vector $u_j$ orthogonal
to the column space and to the other attached vectors. Put
$\alpha=\pi/4$ and take signs by projecting
$\sqrt{\alpha}\,y_j+\sqrt{1-\alpha}\,u_j$ onto a common Gaussian
vector with standard independent coordinates in an orthonormal
basis. For distinct columns with inner product $t$ the expected
product of the signs is
\[
 B(t)=\frac2\pi\arcsin(\alpha t).
\]
Indeed the probability of different signs is the angle between
the enlarged vectors divided by $\pi$, by uniformity of the
projected angle. On $0\le t<1$,
\[
 \frac1{2\sqrt{1+t}}\le
 B'(t)=\frac1{2\sqrt{1-\alpha^2 t^2}}\le
 \frac1{2\sqrt{1-t}} .
\]
Integration, continuity and oddness give
$1+B(t)\ge\sqrt{1+t}$ on the entire interval $[-1,1]$.
Thus every signed pair satisfies~\eqref{test} under one law,
regardless of the number of columns.

For a dominant entry, reverse coordinate signs and permute to
make the coefficients nonnegative with $a_1\ge\sum_{j>1}a_j$.
The row then splits into $a_j(e_1+e_j)$ for $j>1$ and the
remaining nonnegative multiple of $e_1$. For any sign word the
absolute values add, since all nonzero contributions have the
sign of its first coordinate. For three nonnegative entries with
no dominant one, split the row into the three pairs $e_i+e_j$
with coefficients $(a_i+a_j-a_k)/2$, where $k$ is the third
index. All coefficients are nonnegative. The nonzero contributions
have the majority sign. In both arguments the coordinate sign
changes are undone on each summand. The pair and singleton
tests and the triangle inequality now give~\eqref{test}.

Truncating to three entries costs the first amount in $L(a)$
in $\ell^1$. Increasing a largest magnitude until it dominates,
if necessary, costs the second. Replacing the chosen approximation
by $a$ changes the expected absolute sign value by at most $L(a)$
and the norm of the vector sum by at most $L(a)$. Sum over rows.
\end{proof}

Consequently a witness with vector score $Q>0$ and
$C(M)<(173/250)Q$ must satisfy
\[
 \sum_i L(M_i)>
 \frac{1-(173/250)\sqrt2}{1+\sqrt2}\,Q ,
\]
and also the transposed condition. This is an additional
necessary condition on arbitrary candidate matrices.
\section{Reproducing the certificate}\label{implementation}
The source bundle contains the certificate and both verifiers in
\texttt{anc}. They use only the Python standard library. Run
\texttt{python3 verify.py} there with assertions enabled.
No solver, sampling procedure or saved list of inequalities
is needed to verify the result.

\subsection{Ordering and storage}
Within a relation take the distinct normal labels in increasing
order. The six choices at a sign normal start with positivity and
continue with the doubled position $1,\ldots,5$. At a coordinate
normal use the four sign words of Section~2 in lexicographic
order, with positive entries first. Order the resulting tuples
lexicographically. Keep the first tuple in each orbit under the
stabilizer of the weighted relation. In applying a symmetry, restore
the sign convention on four-entry rows by changing all four
nonzero signs together when necessary.

The outer JSON list uses the order of~\eqref{reps}, then this
tuple order. An empty tree requests the direct triangle check.
Each other tree lists its nodes in preorder, lower half first.
A single integer in a one-element list is the edge number to
bisect, counting from one. A leaf is a list starting with zero,
followed by one positive price per radical in normal order and
then the lower triangle of $R$, row by row including the diagonal.

\subsection{The two checks}
The program \texttt{pentagon.py} follows the projection and minor
enumeration in Section~3. It forms each right side from Section~2
and checks the cancellation of the representative normals.
It uses fraction-free symmetric elimination to test the leading
principal minors of $R$. For each edge it uses scaled integer
endpoints and the stationary point of the concave part of
$q_e$. It checks that every split has both children and that no
rows of the certificate are left over.

The second program \texttt{polar.py} enumerates the $140$ row
directions by exterior products. It obtains the linear constraints
by summing each absolute score against the $16$ sign characters.
For the positive dependences it starts with the nonnegative
orthant on $26$ variables and inserts the five coordinate equations
one at a time. At each step keep the rays with zero residual and
combine every pair of rays of opposite residual to give residual
zero. Remove all supports strictly containing a retained support,
then normalize the remaining rays. This suffices because in any
nonnegative combination with total residual zero the positive
and negative residuals can be paired by splitting their masses.
A minimal support gives a unique ray, and after $j$ equations
it has size at most $j+1$. These facts also justify discarding
oversized supports and keeping just one candidate per support.
The program compares the resulting set to the images of the
nine representatives.

For each representative the second program transports the row
vectors themselves to determine the action on choices. It tests
the determinants of the leading squares of $R$ by an expansion
over subsets. Each edge interval is cut at zero when needed and
both quadratic pieces are maximized in rational arithmetic.
The two verifiers share the tree data and the label conventions.

\subsection{Finding the prices}
For clarity we describe the numerical search behind the integer
certificate. Orient each scalar variable so its nonlinear term
is a positive multiple of $x|x|$. On $[l,u]$ with $u>0$, a
concave majorant agrees with $-x^2$ up to
$-(\sqrt2-1)u$, then follows the tangent line to $(u,u^2)$.
If $l$ is beyond the contact point use the chord from $l$ to
$u$. When $u\le0$ the term is already concave.
We maximized the resulting surrogate numerically with a
log-determinant barrier on $G$ and quadratic penalties for
violating the edge intervals. For a current radicand $s_j>0$
we tried $p_j/S$ near $w_j/(2\sqrt{s_j})$. We took $R/S$
near a positive multiple of $G^{-1}$ from the barrier, with a
small diagonal allowance after rounding. When the comparison
was insufficient we bisected a coordinate with a large gap
between the majorant and the original term. The proof uses
only the final integers, with the original function
\eqref{pair} in every leaf.

\end{document}